\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{
  pdftitle={Three truncated supercongruences for an Apery-like sequence},
  pdfauthor={Huimin Zheng},
  pdfsubject={Number Theory},
  pdfkeywords={Apery-like numbers, supercongruences, Legendre polynomials, Pade approximation}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Fp}{\mathbb F_p}
\newcommand{\qp}{q_p(2)}

\title{Three truncated supercongruences for an Ap\'ery-like sequence}
\author{Huimin Zheng\\[1pt]
\small Anhui Science and Technology University, Fengyang, Anhui 233100, China\\
\small \texttt{zhenghm@ahstu.edu.cn}; ORCID: 0009-0004-8605-2713}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For
\[
G_n=\sum_{k=0}^n4^k\binom{2n-2k}{n-k}^{2}\binom{2k}{k},
\]
we prove all six cases of a conjecture of Z.-H. Sun concerning the three
truncated sums with denominators $(-16)^n$, $8^n$, and $32^n$ modulo
$p^2$.  An exact finite-tail transformation reduces the problem to classical
truncated Legendre periods and one divided-difference correction polynomial.
At split primes, the correction is evaluated by a diagonal Pad\'e gap for
$\log(1+z)$ whose denominator is a Legendre polynomial.  At inert primes,
reflection and a root--Wronskian identity give the required evaluations.
Together with known CM evaluations of the Legendre periods, these identities
prove the conjecture.  Thus one correction polynomial, rather than three
separate hypergeometric expansions, accounts for the common split--inert
dichotomy and the different first-order boundary terms.  The complete
six-branch theorem for the original
finite-sum definition of $G_n$ has also been formalized and kernel-checked in
Lean~4, without custom mathematical axioms or proof placeholders.  The
formalization supplies an independent audit of every residue class, including
the exceptional prime $p=3$.
\end{abstract}



\section{Introduction and statement of the result}

Truncated hypergeometric sums often remember arithmetic information about
the algebraic family from which they arise.  A congruence modulo $p$ may
then follow from a finite-field symmetry, while a congruence modulo $p^2$
requires control of the first term discarded by that symmetry.  The latter
is the essential issue here: none of the three sums below is itself a single
classical hypergeometric period, and the omitted tail contributes at exactly
the precision of Sun's conjecture.

The three denominators are not unrelated special cases.  After the binomial
transform, they lead to the parameters $1/2,2,-1$, which form the orbit of
the CM value $\lambda(i)=1/2$ under the elementary transformations of the
Legendre family.  This accounts for the common split--inert dichotomy in
$\mathbb Q(i)$.  It does not, however, evaluate the first-order tail.  Our
main contribution is an exact finite-tail formula and two finite polynomial
arguments that evaluate its correction in both residue classes of $p$.

Let
\begin{equation}\label{eq:G}
G_n=\sum_{k=0}^n4^k\binom{2n-2k}{n-k}^{2}\binom{2k}{k}.
\end{equation}
The same sequence has recently been studied through congruences for the
individual terms $G_{2p}$, $G_{2p-1}$, and $G_{3p}$ \cite{Mao2025}, and
through general recurrence identities and weighted sums of $G_n^2$
\cite{Sun2026}.  Those results concern endpoint values or weighted square
sums; the problem here is instead to evaluate three unweighted truncated
sums of the $G_n$ themselves.
Other conjectures from Sun's same collection have been treated by
harmonic-sum and combinatorial methods, including three Ap\'ery and
Ap\'ery-like congruences proved by Mao and ZhaoSong \cite{MaoZhaoSong2023}.
The finite-tail correction studied here is of a different form and is the
reason for the Legendre--Pad\'e and root--Wronskian arguments below.
The following theorem is Conjecture 2.3 of Z.-H. Sun \cite{Sun2020}.

\begin{theorem}\label{thm:main}
Let $p$ be an odd prime.  If $p\equiv1\pmod4$, write
$p=x^2+4y^2$ with $4\mid x-1$, and put
\[
U_p=2x-\frac{p}{2x}.
\]
Then
\begin{align}
\sum_{n=0}^{p-1}\frac{G_n}{(-16)^n}&\equiv U_p\pmod {p^2},\label{eq:aS}\\
\sum_{n=0}^{p-1}\frac{G_n}{8^n}&\equiv
(-1)^{(p-1)/4}U_p\pmod {p^2},\label{eq:bS}\\
\sum_{n=0}^{p-1}\frac{G_n}{32^n}&\equiv
(-1)^{(p-1)/4}U_p\pmod {p^2}.\label{eq:cS}
\end{align}
If $p=4r+3$ and $C=\binom{2r}{r}$, then
\begin{align}
\sum_{n=0}^{p-1}\frac{G_n}{(-16)^n}&\equiv pC^{-1}\pmod {p^2},\label{eq:aI}\\
\sum_{n=0}^{p-1}\frac{G_n}{8^n}&\equiv
(-1)^{r+1}\frac{3p}{2C}\pmod {p^2},\label{eq:bI}\\
\sum_{n=0}^{p-1}\frac{G_n}{32^n}&\equiv
(-1)^r\frac{p}{2C}\pmod {p^2}.\label{eq:cI}
\end{align}
\end{theorem}

The proof separates the known and new arithmetic cleanly.  Proposition
\ref{prop:red} writes each target sum as a classical truncated Legendre
period plus $p$ times a divided-difference polynomial $D$.  Published CM
evaluations determine the period.  When $p\equiv1\pmod4$, reflection
reduces the correction to one value and a diagonal Pad\'e gap for
$\log(1+z)$ evaluates it.  When $p\equiv3\pmod4$, the relevant parameters
are roots of an odd Legendre polynomial; a root--Wronskian identity then
determines the correction from the derivative at those roots.  These two
mechanisms cover all six assertions of Theorem \ref{thm:main}.

The argument is finite once the classical period evaluations have been
imported.  Section~2 derives the tail formula.  Sections~3 and~4 treat split
and inert primes, respectively.  Exact computations described at the end
serve only as independent diagnostics.

There is also a complete Lean~4 formalization of Theorem~\ref{thm:main}, built
on the original finite convolution \eqref{eq:G}, rather than on a restated
abstract sequence.  Its exported declaration is
\texttt{Sun23.sunConjecture23}, of type \texttt{Sun23.SunConjecture23}.  It quantifies over
the same prime classes and proves all six congruences as equalities in
$\mathbb Z/(p^2)\mathbb Z$.  The formal route does not assume the published CM
period evaluations as axioms: for the split case it instead derives the CM
value by finite Gaussian and Jacobi sum arguments.  Thus the mechanization is
an additional proof audit, not merely a numerical check or a formal wrapper
around the conclusion.

\section{A finite-tail reduction}

Set $h=(p-1)/2$ and
\[
L(a)=\sum_{k=0}^{h}\frac{\binom{2k}{k}^2}{a^k},
\qquad
Q_h(t)=\sum_{k=0}^{h}\binom hk^2t^k.
\]
For $u\in\Fp$ define the formal polynomial integral
\begin{equation}\label{eq:D}
D(u)=u\int_0^1\frac{Q_h(u)-Q_h(t)}{u-t}\,dt.
\end{equation}
Every denominator occurring here is at most $h<p$, so this is well defined
over $\Fp$.  We also write
\[
S(m)=\sum_{n=0}^{p-1}\frac{G_n}{m^n}.
\]
Whenever $pD(u)$ occurs in a congruence modulo $p^2$, any $p$-integral
lift of the value $D(u)\in\Fp$ is understood; the resulting residue class
is independent of the lift.

The polynomial $D$ should be viewed as the first-order error made when an
infinite binomial generating function is truncated at $p-1$.  Keeping it
as a divided difference, rather than expanding it into harmonic sums, makes
both the reflection symmetry and the Legendre-polynomial structure visible.

\begin{proposition}[finite-tail reduction]\label{prop:red}
For $m\in\mathbb Z_p^\times$, put $z=16/m$ and assume $1-z$ is a unit.
Then
\begin{equation}\label{eq:redgeneral}
\sum_{n=0}^{p-1}\frac{G_n}{m^n}
\equiv\frac{1-z^p}{1-z}L(16-m)-pD\!\left(\frac{z}{z-1}\right)
\pmod {p^2}.
\end{equation}
In particular,
\begin{align}
S(-16)&\equiv L(32)-pD(1/2),\label{eq:red1}\\
S(8)&\equiv(2^p-1)L(8)-pD(2),\label{eq:red2}\\
S(32)&\equiv2(1-2^{-p})L(-16)-pD(-1)\pmod {p^2}.
\label{eq:red3}
\end{align}
\end{proposition}

\begin{proof}
Sun's binomial transform \cite[Theorem 2.1]{Sun2020} is
\[
G_n=\sum_{k=0}^n\binom nk(-1)^k\binom{2k}{k}^{2}16^{n-k}.
\]
After interchanging the two finite sums, introduce
$I_k=\sum_{n=k}^{p-1}\binom nkz^n$.  Truncating
$\sum_{n\ge k}\binom nkz^n=z^k/(1-z)^{k+1}$ gives the exact identity
\[
I_k=\frac{z^k}{(1-z)^{k+1}}-
z^p\sum_{j=0}^k\binom p{k-j}\frac{z^j}{(1-z)^{j+1}}.
\]
For $1\le a<p$ use
$\binom pa\equiv p(-1)^{a-1}/a\pmod {p^2}$.  Terms with $k>h$ vanish
modulo $p^2$ because $p\mid\binom{2k}{k}$.  The main term becomes
$((1-z^p)/(1-z))L(16-m)$.  To identify the correction without hiding
its sign, put
\[
 \alpha_k=(-1)^k\frac{\binom{2k}{k}^2}{16^k},
 \qquad u=\frac{z}{z-1}.
\]
After the term with $j=k$ has been absorbed into the main term, the
remaining part is
\[
 -p z^p\sum_{k=1}^{h}\alpha_k\sum_{j=0}^{k-1}
 \frac{(-1)^{k-j-1}}{k-j}\frac{z^j}{(1-z)^{j+1}}pmod {p^2}.
\]
Now $z^p\equiv z\pmod p$ and
$\alpha_k\equiv(-1)^k\binom hk^2\pmod p$.  Substitution of
$u=z/(z-1)$ therefore turns the last display into
\[
 -p\sum_{k=1}^{h}\binom hk^2
       \sum_{j=0}^{k-1}\frac{u^{j+1}}{k-j}=-pD(u).
\]
All denominators $k-j$ are smaller than $p$, so the reduction is valid.
This proves \eqref{eq:redgeneral}; the three displayed specializations
follow immediately.
\end{proof}

We shall use the classical CM evaluations
\begin{align}
L(32)&\equiv U_p &&(p\equiv1\pmod4),\label{eq:L32split}\\
L(8)\equiv L(-16)&\equiv
\left(\frac2p\right)U_p &&(p\equiv1\pmod4),\label{eq:L8split}\\
L(32)&\equiv0 &&(p\equiv3\pmod4),\label{eq:L32inert}\\
L(8)&\equiv(-1)^r\frac{p}{2C},\quad
L(-16)\equiv-(-1)^r\frac{p}{2C}
&&(p=4r+3),\label{eq:Linert}
\end{align}
all modulo $p^2$.  Equation \eqref{eq:L8split} is
\cite[Theorem 2.9]{Sun2011}, and \eqref{eq:Linert} follows from
\cite[Theorem 1.3(i), (1.6)]{Sun2013}.  Indeed, for $p=4r+3$ the
binomial coefficient used there satisfies
\[
 \binom{(p+1)/2}{(p+1)/4}=\binom{2r+2}{r+1}
 =\frac{2(2r+1)}{r+1}C\equiv-4C\pmod p.
\]
Since that reciprocal is multiplied by $p$, this reduction modulo $p$
has precisely the accuracy needed for \eqref{eq:Linert}.  Equation
\eqref{eq:L32inert} is the
$a=-1/2$, $x=0$ specialization of \cite[(1.9)]{Sun2014}; the omitted
terms are individually divisible by $p^2$.  Finally,
\eqref{eq:L32split} follows from Beukers' CM theorem
\cite[Theorem 1.7 and Appendix B, \S8.1]{Beukers}.  We spell out the
specialization because its normalization matters.  In that theorem take
\[
 N=4,\qquad \alpha=i/2,\qquad
 \Phi(t)=\sum_{k\ge0}\binom{2k}{k}^{2}t^k.
\]
The cited appendix verifies Assumption (I) with
$t(\tau)=\lambda(2\tau)/16$ and
$\Theta=\eta_2^{10}/(\eta_1^4\eta_4^4)$, a weight-one modular form with
the odd quadratic character modulo $4$.  If
$p=x^2+4y^2$ and $x\equiv1\pmod4$, put $c=4y$ and $d=x$.  Then
\[
 N|\alpha|^2=1,\qquad N(\alpha+\bar\alpha)=0,\qquad N\mid c,
 \qquad |c\alpha+d|^2=p,
\]
and the character value at $d=x$ is $1$.  Choose the $p$-adic embedding
for which $v=x+2yi$ is a unit.  Since $t(\alpha)=1/32$, Beukers' theorem
gives
\[
 \Phi_p(1/32):=\sum_{k=0}^{p-1}\binom{2k}{k}^{2}32^{-k}
 \equiv v\pmod {p^2}.
\]
For $k>h$ every summand is divisible by $p^2$, so the left side may be
replaced by $L(32)$.  The conjugate of $v$ is $p/v$, whence
$v+p/v=2x$ and $v\equiv2x\pmod p$.  Consequently
\[
 v=2x-\frac p v\equiv2x-\frac p{2x}=U_p\pmod {p^2},
\]
which proves \eqref{eq:L32split}.  Thus $U_p$ is the required
modulo-$p^2$ approximation to the unit root, not an asserted exact value.

\section{Split primes: reflection and a Pad\'e gap}

Assume $p\equiv1\pmod4$, so $h$ is even.  Vandermonde's identity gives
\begin{equation}\label{eq:reflection}
Q_h(1-t)\equiv Q_h(t)\pmod p.
\end{equation}
Indeed, the coefficient of $t^j$ on the left is
\[
(-1)^j\binom hj\binom{2h-j}{h}\equiv\binom hj^2\pmod p.
\]
It follows at once from \eqref{eq:D}, by $t\mapsto1-t$, that
\begin{equation}\label{eq:Dhalf}
D(1/2)=0,
\end{equation}
and that
\begin{equation}\label{eq:Dreflectsplit}
D(2)\equiv2D(-1),\qquad Q_h(2)\equiv Q_h(-1)\pmod p.
\end{equation}

The remaining correction is evaluated by a finite Pad\'e identity.

\begin{lemma}[Legendre--Pad\'e correction]\label{lem:pade}
For $p\equiv1\pmod4$,
\begin{equation}\label{eq:padeanswer}
D(-1)\equiv\qp Q_h(-1),\qquad
D(2)\equiv2\qp Q_h(2)\pmod p,
\end{equation}
where $\qp=(2^{p-1}-1)/p$.
\end{lemma}

\begin{proof}
Put
\[
b_k=\binom hk\binom{2h-k}{h},\qquad
B_h(z)=\sum_{k=0}^h b_kz^k,
\]
and write $B_h(z)\log(1+z)=\sum_{m\ge1}c_mz^m$.
We first claim the Pad\'e gap
\begin{equation}\label{eq:gap}
c_{h+1}=\cdots=c_{2h}=0.
\end{equation}
For $1\le j\le h$, coefficient extraction and the change $l=h-k$ give
\[
c_{h+j}=(-1)^{j-1}\sum_{l=0}^h
\frac{(-1)^l}{j+l}\binom hl\binom{h+l}{h}.
\]
Murphy's expansion identifies the sum, up to the displayed sign, with
\(
\int_0^1x^{j-1}P_h(1-2x)\,dx
\), which vanishes by Legendre orthogonality.  Thus \eqref{eq:gap} holds.

Let $A=\sum_{m=1}^hc_m$ and $B=B_h(1)$.  Since $2h=p-1$,
\begin{equation}\label{eq:bmodp}
b_k\equiv(-1)^k\binom hk^2,\qquad b_{h-k}\equiv b_k\pmod p.
\end{equation}
Write $A_k=\sum_{j=1}^k(-1)^{j-1}/j$.  The first coefficient range
then gives
\[
A=\sum_{k=0}^h b_kA_{h-k}
 \equiv\sum_{k=0}^h b_kA_k\pmod p,
\]
where the congruence follows by $k\mapsto h-k$ and
$b_{h-k}\equiv b_k$.  The extended range allowed by \eqref{eq:gap}
gives, exactly,
\[
A=\sum_{k=0}^hb_kA_{p-1-k}.
\]
Since
$A_{p-1-k}\equiv A_{p-1}-A_k$, we obtain
$2A\equiv A_{p-1}B$.  Eisenstein's congruence
$A_{p-1}\equiv2\qp\pmod p$ yields $A\equiv\qp B$.
Finally \eqref{eq:bmodp} identifies
$A$ with $D(-1)$ and $B$ with $Q_h(-1)$.  The second congruence follows
from \eqref{eq:Dreflectsplit}.
\end{proof}

We now prove the split half of Theorem \ref{thm:main}.  Equation
\eqref{eq:Dhalf}, \eqref{eq:red1}, and \eqref{eq:L32split} give
\eqref{eq:aS}.  Moreover
\[
2^p-1\equiv1+2p\qp,\qquad
2(1-2^{-p})\equiv1+p\qp\pmod {p^2}.
\]
Also $Q_h(2)\equiv L(8)$ and $Q_h(-1)\equiv L(-16)\pmod p$.
Thus Lemma \ref{lem:pade} cancels the two Fermat-quotient corrections in
\eqref{eq:red2} and \eqref{eq:red3}.  Equation \eqref{eq:L8split}, with
$(2/p)=(-1)^{(p-1)/4}$, proves \eqref{eq:bS} and \eqref{eq:cS}.

\section{Inert primes: a root--Wronskian identity}

Assume $p=4r+3$, so $h=2r+1$, and put $C=\binom{2r}{r}$.
Modulo $p$,
\begin{equation}\label{eq:legendre}
Q_h(t)\equiv P_h(1-2t).
\end{equation}
Since $P_h$ is odd, $Q_h(1/2)=0$.  The palindromic identity
$Q_h(t)=t^hQ_h(1/t)$ then also gives $Q_h(2)=0$.

\begin{lemma}\label{lem:inertD}
One has
\begin{equation}\label{eq:inertD}
D(1/2)\equiv-C^{-1},\quad
D(2)\equiv2(-1)^rC^{-1},\quad
D(-1)\equiv-(-1)^rC^{-1}\pmod p.
\end{equation}
\end{lemma}

\begin{proof}
For the first value, \eqref{eq:legendre} and $x=2t-1$ give
\[
D(1/2)=-\frac12\int_{-1}^1\frac{P_{2r+1}(x)}x\,dx.
\]
If $I_r$ denotes the integral, the Legendre recurrence gives
$I_r=-2rI_{r-1}/(2r+1)$ and $I_0=2$.  Hence
\[
I_r=\frac{2(-1)^r4^r}{(2r+1)C}.
\]
Euler's criterion and $2r+1\equiv-1/2\pmod p$ show
$(-1)^r4^r\equiv2r+1$, proving $D(1/2)=-C^{-1}$.

For completeness we establish the required Wronskian identity entirely
with finite polynomials before reducing modulo $p$.  Define
\[
 W_{n-1}(a)=\frac12\int_{-1}^{1}
 \frac{P_n(a)-P_n(x)}{a-x}\,dx,\qquad W_{-1}=0.
\]
This is a polynomial over $\mathbb Q$, with $W_0=1$.  The Legendre
recurrence and $\int_{-1}^{1}P_n(x)\,dx=0$ for $n\ge1$ give
\[
 (n+1)W_n=(2n+1)aW_{n-1}-nW_{n-2}\qquad(n\ge1).
\]
If $R_n=P_{n-1}W_{n-1}-P_nW_{n-2}$, the same recurrence gives
$R_1=1$ and $R_n=(n-1)R_{n-1}/n$.  Hence the polynomial identity
\begin{equation}\label{eq:finiteWronskian}
 n\bigl(P_{n-1}W_{n-1}-P_nW_{n-2}\bigr)=1
\end{equation}
holds over $\mathbb Q$.  Together with
\[
 (1-a^2)P_n'(a)=n\bigl(P_{n-1}(a)-aP_n(a)\bigr),
\]
it shows that, at any root of $P_n$,
\begin{equation}\label{eq:rootWronskian}
 (1-a^2)P_n'(a)W_{n-1}(a)=1.
\end{equation}
This passage is also legitimate in characteristic $p$: one has
$P_n\in\mathbb Z[1/2][a]$, and the defining difference quotient for
$W_{n-1}$ introduces only the integration denominators $1,\ldots,n$.
For $n=h<p$, all the displayed identities therefore lie in
$\mathbb Z_{(p)}[a]$ and may first be reduced in $\Fp[a]$ and then
evaluated at a root there; no complex lift of that root is being used.

Now let $u\ne0,1$ be a root of $Q_h$ and set $a=1-2u$.  Then
$1-a^2=4u(1-u)\ne0$.  Formal substitution in the difference quotients
gives, in $\Fp$,
\[
 D(u)\equiv-2uW_{h-1}(a),\qquad
 Q_h'(u)\equiv-2P_h'(a).
\]
Using \eqref{eq:rootWronskian}, we obtain
\begin{equation}\label{eq:wronskian}
D(u)Q_h'(u)\equiv\frac1{1-u}\pmod p.
\end{equation}
At $u=2$, palindromy and the coefficient of $x$ in $P_{2r+1}(x)$ give
\[
P_{2r+1}'(0)=(-1)^r\frac{(2r+1)C}{4^r},\qquad
Q_h'(2)\equiv(-1)^{r+1}\frac C2.
\]
Indeed, $Q_h'(1/2)\equiv-2P_h'(0)$, while differentiating
$Q_h(t)=t^hQ_h(1/t)$ at the root $t=2$ gives
$Q_h'(2)=-2^{h-2}Q_h'(1/2)$.  Since $2^{h-1}=4^r$, this is
$(-1)^rhC$, and $h=2r+1\equiv-1/2\pmod p$ yields the displayed value.
Equation \eqref{eq:wronskian} yields
$D(2)\equiv2(-1)^rC^{-1}$.  Finally, reflection of \eqref{eq:D} using
$Q_h(1-t)\equiv-Q_h(t)$ gives $D(-1)\equiv-D(2)/2\pmod p$.
\end{proof}

Substituting Lemma \ref{lem:inertD} and
\eqref{eq:L32inert}--\eqref{eq:Linert} into
\eqref{eq:red1}--\eqref{eq:red3} proves \eqref{eq:aI}--\eqref{eq:cI}.
Here the prefactors in \eqref{eq:red2} and \eqref{eq:red3} may be replaced
by $1$ modulo $p$, because the corresponding $L$-values are divisible by
$p$.  This completes the proof of Theorem \ref{thm:main}.

For the smallest inert prime $p=3$, the formulas above remain valid:
$h=1$, $r=0$, $C=1$, $Q_h(t)=1+t$, and $D(u)=u$ in $\mathbb F_3$.
Thus the three correction values are all $2$.  Directly,
$G_0=1$, $G_1=12$, and $G_2=164$, giving
$(S(-16),S(8),S(32))\equiv(3,0,6)\pmod9$, as asserted.

\section*{Computational and formal verification}

The accompanying exact-arithmetic programs verify the Pad\'e gaps for
$1\le h\le30$, the split correction identities for $5\le p<1000$, the
inert correction identities for $7\le p<1000$, and the original three
congruences directly for every odd prime $3\le p<500$.  The case $p=3$
is also checked explicitly above.
These computations are diagnostic and are not used as substitutes for the
symbolic proofs.

The complete theorem was separately checked in Lean~4.34.1 using mathlib at
commit \texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}
\cite{Lean4,Mathlib}.  The frozen project completed a whole-library build of
3232 tasks.  Its final theorem is the declaration
\texttt{Sun23.sunConjecture23}, of type \texttt{Sun23.SunConjecture23}; an
axiom audit reports
only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The audited sources contain no \texttt{sorry}, \texttt{admit}, custom
mathematical axiom, or skipped kernel check.  In particular, the
formalization covers the original definition of $G_n$, the prime $p=3$, and
all three split and all three inert congruences modulo $p^2$.

\section*{Use of generative artificial intelligence}

OpenAI Codex found the proof and was used to prepare the manuscript. The text was generated primarily by AI. No part of this contribution has been checked and understood by a human at the time of submission.

\section*{Statements and Declarations}

\noindent\textbf{Funding.} No funding was received for this work.

\noindent\textbf{Competing interests.} The author declares no competing
interests.

\noindent\textbf{Data availability.} Exact verification programs are
available at the
\href{https://github.com/huiminZheng-collab/sun-conjecture-2-3-proof-candidate}
{public GitHub repository}.  The frozen Lean sources and the build and axiom audit records are retained separately. They are not included in this submission.

\end{document}